\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.13in]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Hyperfiniteness of Borel actions of countable amenable groups},
  pdfkeywords={Hyperfinite equivalence relations, amenable groups, Borel actions}
}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.25em#1}}

\title[The Weiss problem]
{Countable amenable group actions \\and hyperfinite equivalence relations}
\author{Ruijun Wang}
\date{}

\begin{document}
\begin{abstract}
We prove that every Borel action of a countable amenable group on a standard Borel space has a hyperfinite orbit equivalence relation, answering a question of Weiss.
\end{abstract}
\maketitle
\raggedbottom

\section{Introduction}\label{sec:intro}

Let a countable discrete group $\Gamma$ act on a standard
Borel space $X$ by Borel maps. Its orbit relation is
\[
     x\,E_\Gamma^X\,y \quad\Longleftrightarrow\quad
             (\exists g\in\Gamma)\ y=gx.
\]
A Borel equivalence relation is \emph{finite} if each of its
classes is finite. It is \emph{hyperfinite} if it is the union
of an increasing sequence of finite Borel equivalence relations.

\begin{theorem}\label{thm-weiss}
For every Borel action of a countable amenable group $\Gamma$
on a standard Borel space $X$, there are finite Borel equivalence
relations $E_n$ on $X$ such that
\[
                  E_1\subseteq E_2\subseteq\cdots,\qquad
                  \bigcup_{n\ge1}E_n=E_\Gamma^X.
\]
\end{theorem}

In the measure setting, the work of Ornstein and Weiss \cite{OW} and of Connes,
Feldman and Weiss \cite{CFW} gives hyperfiniteness of Borel actions of every amenable group action on an invariant
conull set for each Borel probability measure. Weiss proved hyperfiniteness in Borel setting for
$\Z$ and asked whether it holds for every countable amenable
group.

Jackson, Kechris and Louveau proved it for finitely generated groups of polynomial growth
\cite[Theorem~1.16]{JKL}, Gao and Jackson proved it for countable abelian
groups \cite{GJ}, and Schneider and Seward proved it for countable locally
nilpotent groups \cite{SchS}. Conley, Jackson, Marks, Seward and
Tucker-Drob used Borel asymptotic dimension to reach, in
particular, all polycyclic groups \cite[Corollary~1.9]{CJMST}.
The connection between dimension growth
and hyperfiniteness was developed further by Greb\'ik, Marks,
Rozho\v{n} and Shinko \cite{GMRS}.

\subsection*{Outline of the proof}
The construction starts from a proper length function on the
whole group. The resulting metric on each orbit has at most
exponential ball growth, with a bound independent of that
orbit. At any fixed scale a F{\o}lner set gives a finite list
of Borel partitions into sets of uniformly bounded diameter.
For each point, most entries contain the ball about it in
a single cell. We say
that a partition \emph{pads} a ball if one of its cells
contains the ball.

There are two obstacles to using these lists directly.
Even a very small fraction of failures can grow with the list
length. Further, the point at which we test for failure can
move as we pass from one position to the next. We address
these obstacles in turn.

\begin{enumerate}
\item Sections~\ref{sec:choice} and~\ref{sec:three} give three
partitions per position with a bound on the \emph{number}
of simultaneous misses at any point, independent of the list
length. The key estimate is a simultaneous choice of signs
with a small number of vacancies. Its dependence on the graph
degree is quadratic in the logarithm. Three independent
trials then give the contraction needed across scales.
\item Sections~\ref{sec:local} and~\ref{sec-four} add a fourth
partition. Given a travel allowance $A$, we choose $K$ before
the list length. We exclude $K$ joint misses at increasing
positions along any path of total length at most $KA$.
The first three partitions limit the number of positions
requiring a test at each site. A Borel local lemma makes the
exclusion hold at every starting point.
\item Section~\ref{sec-sync} uses one such list at each stage.
A function recording the maximum number of misses minus
a travel cost in one list selects a position in the preceding
list. Taking the least solution of this recursion gives useful
positions infinitely often at every point.
\item Section~\ref{sec-parity} makes these choices permanent.
The diameter bound at stage $n$ becomes available only after
the failure bound at stage $n+1$ has been fixed. We therefore
merge classes two stages apart. Finitely many increasing
sequences suffice, and on each orbit a single one of them
exhausts that orbit.
\end{enumerate}

We give all the selection and partition arguments used in
the proof. A single metric treats all generators at once,
including when the group is infinitely generated.

\subsection*{AI declaration}
AI models are from gpt 6 to 6.3. The proof is formalized in Lean and available on \href{https://www.github.com/RayjunWang/weiss-problem}{github}. The author has reviewed the formal statement of the main theorem.

The argument in this paper does not show measure hyperfinite is hyperfinite.
\section{Preliminaries}\label{sec:prelim}

We take actions on the left. We use $[m]=\{1,\ldots,m\}$,
$[0]=\varnothing$, $u_+=\max(u,0)$, and natural logarithms.
We may assume $X$ is nonempty. An absolute constant denoted
by $C$ can increase from one estimate to the next.

\subsection{The finite form of amenability}
An amenable discrete group admits a left invariant mean
on its bounded real functions, that is, a positive linear
functional taking the value one on the constant one and
unchanged by left translations. We recall the direction of
the F{\o}lner criterion \cite{Folner} that we need.

\begin{lemma}\label{lem-Folner}
Let $\Gamma$ be a countable amenable group. For every finite
$T\subseteq\Gamma$ and $\xi>0$ there is a finite nonempty
$F\subseteq\Gamma$ with
\begin{equation}\label{eq-Folner}
             |Fh\mathbin{\triangle}F|<\xi |F|
                                  \qquad (h\in T).
\end{equation}
\end{lemma}

\begin{proof}
Precompose the functions with inversion to obtain a right
invariant mean. Thus we have
a positive linear functional taking the constant one to one
and invariant under $f(g)\mapsto f(gh)$. We may assume
$T\ne\varnothing$.

For a finitely supported probability $u$ let
$(u h)(g)=u(gh^{-1})$. We claim there is such a $u$ with
\begin{equation}\label{eq-finite-Reiter}
                    \sum_{h\in T}\|u h-u\|_1<\xi .
\end{equation}
Otherwise take any finite nonempty $E\subseteq\Gamma$.
In the real vector space indexed by
$T\times (E\cup ET)$ the vectors
\[
                     (u h-u)_{h\in T},\qquad \supp u\subseteq E ,
\]
as $u$ ranges over probabilities, form a compact convex
set disjoint from the closed $\ell^1$-ball of radius
$\xi/2$ about zero. To separate the two sets take a pair
of points $v,w$, in that order, of minimum Euclidean
distance. The vector $f=v-w$ is nonzero. Differentiating
the squared distance along segments in each set shows
$\langle f,v'\rangle\ge\langle f,v\rangle>
\langle f,w\rangle\ge\langle f,w'\rangle$ for all $v',w'$
in the respective sets. Normalize $f$ to have supremum
norm one. Its maximum pairing on the ball is now $\xi/2$,
by testing a signed coordinate of maximum absolute value.

Write the resulting vector as functions $f_{h,E}$,
extended by zero to $\Gamma$. Testing the first set on
point masses gives
\[
       \sum_{h\in T}\big(f_{h,E}(gh)-f_{h,E}(g)\big)
                       \ge \xi/2 \qquad (g\in E).
\]
Exhaust $\Gamma$ by increasing nonempty finite sets $E$
and take a subsequence converging at every coordinate by
diagonal selection in $[-1,1]$. The limiting inequality
holds for every $g$. Applying the right invariant mean
gives zero on the left and at least $\xi/2$ on the right,
a contradiction. This proves \eqref{eq-finite-Reiter}.

Finally for $s>0$ put $F_s=\{g:u(g)>s\}$. The integrals
over $s>0$ of $|F_s|$ and $|F_s h\mathbin{\triangle}F_s|$
are respectively $1$ and $\|u h-u\|_1$, by summing lengths
of intervals coordinate by coordinate. The functions here
are finite step functions. By \eqref{eq-finite-Reiter}
some nonempty $F_s$ has the sum of the symmetric differences
over $h\in T$ less than $\xi|F_s|$. It satisfies
\eqref{eq-Folner}.
\end{proof}

\subsection{The orbit metric}
Choose one representative $g_j$ of each inverse pair of
nonidentity elements of $\Gamma$, starting at $j=1$. The
list may be finite or empty. Give $g_j$ and $g_j^{-1}$ cost
$j+2$. Write $|g|$ for the minimum cost of a word representing
$g$, including the empty word. The sum of $2^{-\mathrm{cost}}$
over letters is at most $2\sum_{j\ge1}2^{-j-2}=1/2$.
Summing over word lengths gives total weight at most two.
Thus at most $2^{r+1}$ elements have cost at most $r$.

Define
\[
      \rho(x,y)=\min\{|g|:gx=y\},\qquad \min\varnothing=\infty .
\]
Inversion and concatenation give symmetry and the triangle
inequality. The only element of cost zero is the identity.
Every finite sublevel set is a finite union of graphs of Borel
maps. Hence $\rho$ is a Borel extended metric whose finite
values are integers and whose finite-distance relation
$E_\rho$ is $E_\Gamma^X$. Put
\[
     B(x,r)=\{y:\rho(x,y)\le r\},\qquad
     V(r)=\sup_x |B(x,r)|.
\]
For $M=4$ we have
\begin{equation}\label{eq-growth}
        V(r)\le M^r \qquad (r=0,1,2,\ldots).
\end{equation}
Indeed $2^{r+1}\le4^r$ for $r\ge1$ and $V(0)=1$.

Given $t>0$ and $\xi>0$, use Lemma~\ref{lem-Folner} with
$T=\{h:|h|\le t\}$. Set $m=|F|$, $S=\max_{g\in F}|g|$, and
\[
       \nu_x(z)=\frac1m\#\{g\in F:gx=z\}.
\]
These probability rows are jointly Borel. We have
\begin{equation}\label{eq-rows}
 \supp\nu_x\subseteq B(x,S),\qquad
 \|\nu_x-\nu_y\|_1<\xi \quad\text{if }\rho(x,y)\le t .
\end{equation}
In fact for $y=h x$, $h\in T$, the two rows are the images
of the uniform probabilities on $F$ and $Fh$ under the same
map $g\mapsto gx$. Summing absolute differences after grouping
terms by their images gives an upper bound $|Fh\triangle F|/|F|$.
In particular the estimate takes account of stabilizers.

\subsection{Borel operations}\label{sec:borel}
We record the measurability conventions used throughout the
construction. A standard Borel space is Borel isomorphic to
a Borel subset of a Polish space. Membership in the sets of a
countable base therefore gives an injective Borel binary code
for each point. In particular we can sort finite subsets by
lexicographic order of the codes, and use the sorted tuples
as labels. For any equivalence relation $E$, we write $[x]_E$
for the class of $x$.

All point searches below take place within a single orbit.
Enumerate the elements of $\Gamma$ once and for all. For any
Borel predicate on a point $x$ and a point $y$ in its orbit,
we can test existence of $y$ by a countable disjunction over
$y=gx$. Dropping previous occurrences enumerates the distinct
witnesses by Borel functions on Borel domains. If the witness
set is finite, its cardinality, sorted code and any sums over
it are Borel. The same reasoning applies to searches involving
finitely many additional integer indices. In particular, finite
classes contained in the orbits can be used as Borel labels.

The graphs used below have finite neighbor sets given by
these searches. In any such Borel graph, give each vertex
the shortest initial segment of its binary code distinguishing
it from all its neighbors. This is a countable Borel proper
coloring. If an integer $D$ bounds the degree, process the
color classes in order, assigning the least unused neighbor
color in $[D+1]$ at each vertex. The assignments within the
current class are simultaneous. The resulting coloring is
Borel, proper and finite. This argument applies also to
vertices carrying additional finite indices.

One other operation is minimization of a continuous function
on a finite-dimensional compact box. The endpoints and the
function evaluated at any Borel choice of arguments will be
Borel in the data. After separating the dimensions and
rescaling to a unit cube, the minimum on any closed dyadic
subcube is an infimum over a fixed countable dense set.
Successively choose the first closed child with unchanged
minimum. The centers converge to a Borel choice of minimizer.
We use this procedure on finite cells, putting the coordinates
in the same sorted order at every point of a cell.

\subsection{Partitions from probability rows}
A Borel partition will be specified by equality of Borel labels.
Its \emph{mesh} is the supremum of the $\rho$-diameters of
its cells. A finite mesh implies finite cells by
\eqref{eq-growth}. Different entries in a list of partitions
are allowed to coincide.

\begin{lemma}\label{lem-tickets}
For every $t>0$ and $0<\eta<1$ there are integers $S\ge0$
and $m,N\ge1$ with the following two properties.
\begin{enumerate}
\item There is a rule assigning a label at $x$ from the
values of variables in $[N]^m$ at the points of $B(x,S)$.
It is Borel in $x$ and these values. Equal labels give cells
of mesh at most $2S$. Under independent uniform variables
the probability that $B(x,t)$ is not padded is at most
$\eta$ for each $x$. The test uses only variables in
$B(x,t+S)$.
\item There is a nonempty finite list of Borel partitions
of mesh at most $2S$ such that for each $x$ at most a fraction
$\eta$ of its entries fail to pad $B(x,t)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use \eqref{eq-rows} with $\xi=\eta/(2V(t))$ and the
resulting $m,S$. Replace each probability row by the set
of $m$ tickets
\[
 T_x=\{(z,j)\in X\times[m]:j\le m\nu_x(z)\}.
\]
Integrality and the use of the same indices at every point
give
\begin{equation}\label{eq-tickets}
              |T_x\triangle T_y|=m\|\nu_x-\nu_y\|_1 .
\end{equation}
For the first assertion use the $j$th coordinate of the
variable at $z$ as the priority of $(z,j)$. The label at $x$
is its least-priority ticket, with ties broken in a fixed
Borel order. Points choosing $(z,j)$ belong to $B(z,S)$.

For $\rho(x,y)\le t$ there are at most $2m$ tickets in the
union. Choose $N$ so large that $2m^2/N\le\xi$.
The chance of a tie anywhere in the union is at most this
quantity. Conditional on no tie, the first ticket is uniform
in the union. If it belongs to both sets, the labels agree.
Thus the probability of disagreement is at most
\[
       \frac{|T_x\triangle T_y|}{|T_x\cup T_y|}
                     +\frac{2m^2}{N}\le2\xi.
\]
Sum over $y\in B(x,t)$ to obtain the claim. The triangle
inequality gives the bound on the variables used. Only finite
product probabilities are needed here and below.

For the second assertion join two distinct tickets if they
occur together in $T_x\cup T_y$ for some $\rho(x,y)\le t$,
allowing $x=y$. For a given ticket $(z,j)$ its user must be
in $B(z,S)$, and the other user is within distance $t$ of
that user. The degree of this Borel graph is therefore at most
$2mV(S)V(t)$. Color it properly with finitely many colors
as in Section~\ref{sec:borel}. For each permutation of the
colors take at every point the ticket of first color in the
resulting order. In each tested union the colors are distinct.
A uniform permutation gives a uniform first ticket there,
and the same estimate applies without the tie term.
\end{proof}

The first assertion permits independence at different positions
of a finite list. The second gives an explicit deterministic
list suitable for repeated updates on finite cells. We will
use the two properties separately.

\section{Simultaneous choices with vacancies}\label{sec:choice}

For a positive integer $r$ let $G_r$ join distinct points at
$\rho$-distance at most $r$. Fix $r$ for this section and write
$G=G_r$. Let $D\ge2$ be an integer bounding its degree.
We shall apply the following theorem when different vertices
have different lists of positions that still need a label.
We call the indices in these lists \emph{names}. Agreement
always concerns the same name, regardless of its place in a
local enumeration.

\begin{theorem}[Simultaneous binary choice]\label{thm-binary}
There is an absolute constant $C\ge1$ with the following
property for every graph $G$ and degree bound $D$ as above.
Let $0<\eps<1/2$ and let
$m$ be a positive integer satisfying
\begin{equation}\label{eq-binarysize}
                     m\ge C\eps^{-C}\log^2(2D).
\end{equation}
Fix an arbitrary finite set $I$. At each vertex $x$ give a
set $I_x\subseteq I$ of exactly $m$ distinct names and, for
each $i\in I_x$, a set $A_{xi}\subseteq\{-1,1\}$, possibly
empty. All data are Borel. There is a Borel choice at each
$(x,i)$ with $i\in I_x$ of a sign in $A_{xi}$ or a vacancy
such that
\begin{enumerate}
\item at every $x$ the number of occupied names is at least
\[
                  \sum_{i\in I_x}\frac{|A_{xi}|}{2}-\eps m ,
\]
\item whenever $xy$ is an edge and $i\in I_x\cap I_y$ is
occupied at both ends, the two signs at $i$ agree.
\end{enumerate}
The constant is independent of $|I|$ and of the sets of names.
\end{theorem}

The rest of the section proves the theorem and its extension
to any finite alphabet. We first encode the signs by angles.
There are two parts to the cost at a vertex. The first balances
the available signs. The second bounds changes of angle across
edges. We will show that on every finite cell the interior costs
can be lowered, at the expense of a controlled increase at the
boundary. Lemma~\ref{lem-tickets}(2) will then give a Borel
iteration with a net decrease at every vertex whose cost
remains large.

Throughout this section $C_\eps$ denotes a quantity bounded
above by a fixed polynomial in $\eps^{-1}$, and $c_\eps$
a positive quantity with reciprocal bounded in the same way.
They can change at each occurrence. We record the dependence
because the passage to arbitrary alphabets uses a sequence of
decreasing tolerances.

\subsection{Angles and costs}
In this proof $y\sim x$ includes $y=x$. For each oriented edge $xy$
match $I_x$ to $I_y$ by a bijection $\pi_{xy}$ fixing common
names. Match the others in a fixed order so that
$\pi_{yx}=\pi_{xy}^{-1}$. Use the identity on loops.
In a sum over $i\in I_x$ and $y\sim x$ write $i'=\pi_{xy}i$.
All sums over edges count both orientations, with loops counted
once. Introduce $u_{xi}\in[0,\pi]$ and real numbers
$b^i_{xy}=-b^{i'}_{yx}$. The latter vanish on the loops.
For an integer $N\ge1$ and a parameter $\kappa>0$ put
\begin{align*}
 H_x(u)&=\sum_{\sigma=\pm1}\sum_{l=1}^N
       \left(\frac1m\sum_{i\in I_x:\,\sigma\in A_{xi}}
                                      \cos(lu_{xi})\right)^2,\\
 g^i_{xy}&=\begin{cases}
       (u_{xi}-u_{yi'})^2&i=i',\\
       0&i\ne i',
             \end{cases}\\
 e_{xi}&=\frac1\kappa\log\sum_{y\sim x}
                      \exp\bigl(\kappa(g^i_{xy}+b^i_{xy})\bigr),\\
 K^i_{xy}&=\exp\bigl(\kappa(g^i_{xy}+b^i_{xy}-e_{xi})\bigr),
 \qquad
 G_x=H_x+\frac1m\sum_{i\in I_x}e_{xi}.
\end{align*}
Thus $\sum_y K^i_{xy}=1$, and $e_{xi}\ge0$ by the loop.
The two orientations of an edge give
$2g^i_{xy}\le e_{xi}+e_{yi'}$.
An overbar on a quantity indexed by $i$ will denote its
average over the $m$ names at its initial vertex.

Take $t=\varepsilon/100$. For a sign $\sigma$, approximate the
function
\[
    v\longmapsto
    \min\{1,\max\{0,(\sigma\cos v-t)/t\}\}
\]
uniformly within $t$ by a cosine polynomial of degree $N$.
We can take $1\le N\le C_\varepsilon$ with every coefficient at most
two in absolute value. In detail, convolve on the circle with
the kernel
\[
      \frac{1}{N+1}\left|\sum_{j=0}^N e^{ijv}\right|^2
\]
using normalized arc length. It has mass one by orthogonality
and mass at most $C/\sqrt N$ outside $|v|\le1/\sqrt N$
on $[-\pi,\pi]$, by the formula for a geometric sum.
The Lipschitz bound $1/t$ on the short interval gives total
error at most $C/(t\sqrt N)$. The constant coefficient is
the original mean, at least $1/2-2t$, since the function is
one where $\sigma\cos v\ge2t$ and $\arcsin(2t)/\pi\le2t$.

Suppose $G_x\le\delta$ everywhere. The fraction of names
allowing $\sigma$ and satisfying $\sigma\cos u_{xi}>t$ is
at least
\[
   \frac{\#\{i:\sigma\in A_{xi}\}}{2m}
                                      -4t-2N\sqrt\delta.
\]
Indeed, on the names allowing $\sigma$ the function being
approximated is bounded above by the indicator of this event.
The constant term costs at most $2t$ relative to $1/2$, the
uniform approximation costs at most $t$, and each nonconstant
cosine sum divided by $m$ is bounded by $\sqrt{H_x}$. The two sign choices are
disjoint. Discard positions with $e_{xi}\ge t^2$, losing at most
$\delta m/t^2$ choices per vertex. Opposite remaining signs
on a common name along an edge would require angle difference
greater than $2t$, contradicting the bound on $g^i_{xy}$.
Fix $\delta=c_\varepsilon\in(0,1)$ small enough that
$8t+4N\sqrt\delta+\delta/t^2\le\varepsilon$.
It remains to make every $G_x\le\delta$.

The angular cost satisfies
\begin{equation}\label{ang:lap}
 \Delta H_x\le-2H_x+C_\varepsilon/m,\qquad
 |u_x\cdot\nabla H_x|\le C_\varepsilon\sqrt{H_x}.
\end{equation}
In fact a normalized cosine sum of frequency $l$ has
Laplacian equal to $-l^2$ times itself and squared gradient
at most $l^2/m$. Use the formula for the Laplacian of its
square and Cauchy--Schwarz for the gradient estimate.

\subsection{Decreasing costs on a finite cell}
Use the parameters
\[
 \kappa=A_\varepsilon\log(2D),\qquad
 \tau=a_\varepsilon/\kappa,\qquad
 m\ge B_\varepsilon\kappa^2.
\]
Here $A_\varepsilon,B_\varepsilon$ will be sufficiently large
of order at most $C_\varepsilon$, and $a_\varepsilon\le1$ will
be sufficiently small with $a_\varepsilon^{-1}\le C_\varepsilon$.
Take $\kappa\ge1$, $\tau\le1$ and
$D e^{-\kappa}\le\tau/100$. The last condition can be ensured
by increasing $A_\varepsilon$ after fixing $a_\varepsilon$.

Fix $L\ge100/\tau$. In a nonempty finite cell $V$ let $D_0$
be the points having a neighbor outside $V$ and put
$c_x=1-L\mathbf1_{D_0}(x)$.
Keep fixed the angles outside $V$ and on $D_0$, and the skews
on all edges except the internal ones. For any $0<s\le\delta/6$
we claim that one can arrange
\begin{equation}\label{ang:drop}
          G_x\le d_x-sc_x+s/4,\qquad
          d_x=\max\{G_x^{\rm old},\delta/2\}
                                  \quad (x\in V).
\end{equation}
Minimize over the free variables and $0\le\sigma\le s$ the
function
\begin{equation}\label{ang:min}
       \sum_{x\in V}(G_x-d_x+\sigma c_x)_+^3-s^2\sigma/64.
\end{equation}
The old values at $\sigma=0$ give zero. A nonpositive value
bounds each $G_x-d_x+\sigma c_x$ by $s/4$, and thus each
$e_{xi}$ by $m(d_x+s(L+1))$. Each internal skew is bounded
on both sides by using the two orientations. A minimum
therefore exists on a compact box containing the entire nonpositive
sublevel set. It is a global minimum with the internal skews
unrestricted. The box and the minimizer can be chosen Borelly by
Section~\ref{sec:borel}, taking a common integer bound for the
absolute values of the internal skews, larger than all
$m(d_x+s(L+1))$ in the cell. Free angles at this minimizer satisfy the
unconstrained differential tests in $\mathbb R$, since folding
all angles back by $\arccos(\cos v)$ preserves $H_x$, fixes
the prescribed angles and never increases a difference.

If $\sigma=s$, the $s/4$ bound proves \eqref{ang:drop}.
Suppose $\sigma<s$ and put
$w_x=3(G_x-d_x+\sigma c_x)_+^2$ and $w(U)=\sum_{x\in U} w_x$.
The right derivative in $\sigma$ gives
\[
                  w(V)-L w(D_0)\ge s^2/64.
\]
Every point with $w_x>0$ has $G_x\ge\delta/3$ since
$d_x\ge\delta/2$ and $\sigma c_x\le s\le\delta/6$.
Differentiation in the internal skews gives
\begin{equation}\label{ang:rev}
 Q^i_{xy}:=w_xK^i_{xy}=w_yK^{i'}_{yx}
                         \quad(x,y\in V,\ x\sim y).
\end{equation}
Thus all internal neighbors of a positive-weight point have
positive weight. Put $c^i_{xy}=2(u_{xi}-u_{yi'})$ on common
names and zero on the remaining matches. Stationarity in
each free angle at a positive-weight point, using both edge
directions, reads
\begin{equation}\label{ang:stat}
      \partial_i H_x+\frac2m\sum_y K^i_{xy}c^i_{xy}=0.
\end{equation}
The factor two comes from the two orientations, whose
weighted derivatives agree by \eqref{ang:rev}.
The average $\overline Q_{xy}$ is symmetric by
\eqref{ang:rev}, including the matches with $g=0$.

In sums defining flows and their energies use only edges
internal to $V$. At points off $D_0$ these include the entire
row. In sums over pairs
we omit nonadjacent pairs, or assign them zero flow. Let $T$ consist of
the positive-weight vertices outside $D_0$ with
$w_y\le e^\kappa w_x$ for every neighbor $y$.
The other positive-weight vertices outside $D_0$ have total
weight at most $De^{-\kappa}w(V)$, by charging one such
larger neighbor each. Thus $w(V\setminus T)\le\tau w(V)/50$,
$T\ne\varnothing$, and
\begin{equation}\label{ang:bdry}
    \sum_{x\in T,\ y\notin T}\overline Q_{xy}
                         \le w(V\setminus T)\le\tau w(T)/4 .
\end{equation}
For $x\in T$, multiplying the two formulas for $K$ and
using \eqref{ang:rev} gives
\[
 K^i_{xy}=\sqrt{w_y/w_x}
          \exp\bigl(\kappa(g^i_{xy}-(e_{xi}+e_{yi'})/2)\bigr).
\]
Hence $1\le(D+1)\exp(\kappa(\pi^2+1/2-e_{xi}/2))$ and
$e_{xi}\le C$. It follows that
\begin{equation}\label{ang:skew}
           \sum_y K^i_{xy}|b^i_{xy}|^2\le C\quad(x\in T).
\end{equation}
Indeed $b^i_{xy}=e_{xi}-g^i_{xy}+\kappa^{-1}\log K^i_{xy}$.
Under that row law the tail of $-\log K$ at $v\ge0$ is at
most $\min\{1,(D+1)e^{-v}\}$, giving second moment
$O(\log^2(2D))$.

\subsection{Functions supported in the interior}
Write
\[
    \|h\|_w^2=\sum_{x\in V}w_x h_x^2,\qquad
    E(h)=\frac12\sum_{x,y\in V}\overline Q_{xy}(h_x-h_y)^2.
\]
Use the inner product with weights $w$ on subsets of
positive weight vertices. Functions supported on such subsets
are extended by zero. On $0\le\chi\le1$ supported in $T$ maximize
\[
         \tau\|\chi\|_w^2-E(\chi)
                         -(\tau/4)w(\{x:\chi_x>0\}).
\]
This is upper semicontinuous and positive at $\mathbf1_T$
by \eqref{ang:bdry}. Let $S=\{x:\chi_x>0\}$ for a maximizer.
It is nonempty. With
$L_0\chi(x)=\sum_y\overline K_{xy}(\chi_x-\chi_y)$,
\[
                 0\le L_0\chi(x)\le\tau\chi_x\qquad(x\in S).
\]
Indeed the second inequality is equality at an interior
value. At one, the inequality follows by the left derivative
and the lower bound by maximality of the value one.
Write $E_S$ for the same energy using just the edges in $S$.
Expansion of the square gives
\begin{align}
 E(\chi h)
 &=\langle L_0\chi,\chi h^2\rangle_w+
   \tfrac12\sum_{x,y\in S}\overline Q_{xy}
                           \chi_x\chi_y(h_x-h_y)^2 \notag\\
 &\le \tau\|\chi h\|_w^2+E_S(h).
                                                        \label{ang:ground}
\end{align}

We need a family of directions in which the first variation
of every cost vanishes. We will obtain them from
low eigenvectors on $S$. The next estimate ensures that
multiplication by $\chi$ retains a definite fraction of their
norm. For any
function $0\le a\le1$ on $S$ compare the maximum with the
value at $\chi(1-a)$. The decrease of the support penalty gives
\begin{align*}
  (\tau/4)w(\{a=1\})
  &\le \tau\langle\chi^2,2a-a^2\rangle_w
          -2\langle L_0\chi,\chi a\rangle_w+E(\chi a)\\
  &\le 2\tau\langle\chi^2,a\rangle_w+E_S(a),
\end{align*}
where we used \eqref{ang:ground} and $L_0\chi\ge0$ on $S$.
Fix $h\in\ell^2(S,w)$, extended by zero on $V\setminus S$.
For $v>0$ take $a_x=\min\{1,(2|h_x|/v-1)_+\}$ and integrate
against $2v\,dv$. For a fixed vertex the left counts
$0<v\le|h_x|$, and $a_x$ vanishes for $v\ge2|h_x|$.
For $u=|h_x|\ge u'=|h_y|$, the difference of the truncations
is supported in $[u',2u]$ and is at most
$\min\{1,2(u-u')/v\}$. Its square integrates to at most
$16(u-u')^2$, using $4u^2$ if $u'\le u/2$ and
$8\log(4)(u-u')^2$ otherwise. Consequently
\begin{equation}\label{ang:delete}
  (\tau/4)\|h\|_w^2
           \le8\tau\|\chi h\|_w^2+16E_S(h).
\end{equation}

Use an orthonormal eigenbasis $(h_d)$ for the nonnegative
operator $L_S$ of $E_S$ on $\ell^2(S,w)$, in increasing
eigenvalue order. Explicitly
$L_S z(x)=\sum_{y\in S}\overline K_{xy}(z_x-z_y)$.
Set $\eta=\tau/128$ and let the first $p$ eigenvalues
$\lambda_d$ be those at most $\eta$. Constants give $p\ge1$.
Set $f_d=\chi h_d$ for $d\le p$ and
$U=\sum_{d\le p}\|f_d\|_w^2$. By \eqref{ang:delete},
$\|f_d\|_w^2\ge1/64$ for these vectors. By
\eqref{ang:ground} and Bessel's inequality we have
\begin{equation}\label{ang:low}
 U\ge p/64,\qquad E(f_d)\le2\tau\|f_d\|_w^2,\qquad
 \sum_{d\le p}|\langle f_d,z\rangle_w|^2\le\|z\|_w^2 .
\end{equation}
For the last bound use $\langle h_d,\chi z\rangle_w$.

\subsection{Second derivatives}
Fix $f=f_d$, $d\le p$. Use one direction for each distinct
name $j$ on $S$. In direction $j$ the angle velocity is
$v_{xi}=f_x\mathbf1_{\{i=j\}}$. Thus only free angles vary.
We will also vary internal skews with velocities denoted by
$\dot b$. All curves are linear in these variables, with $\sigma$ fixed.
The purpose of the skew velocities will be to make every
$\dot G_x$ vanish, so that the second derivative of the objective
in \eqref{ang:min} is exactly $\sum_xw_x\ddot G_x$.
By differentiating the logarithm,
\begin{align}
 \dot G_x
   &=\nabla H_x\cdot v_x+
        \frac1m\sum_{i,y}K^i_{xy}(\dot g^i_{xy}+\dot b^i_{xy}),
                                                        \label{ang:first}\\
 \ddot G_x
   &\le \nabla^2 H_x[v_x,v_x]
        +\frac1m\sum_{i,y}K^i_{xy}\ddot g^i_{xy}
        +\frac{\kappa}m\sum_{i,y}K^i_{xy}
                                  (\dot g^i_{xy}+\dot b^i_{xy})^2 .
                                                        \label{ang:second}
\end{align}
The inequality drops the negative square of the mean in
an expression for the variance. On crossing edges the derivatives
of $g+b$ vanish. The row
normalization defining $K$ may still change.

We first estimate the first two terms in \eqref{ang:second} with
weights $w_x$ over vertices and over the directions $j$.
The result is at most
\[
              \sum_x w_x f_x^2\Delta H_x+4E(f).
\]
Indeed at $x\in S$ each of its $m$ angles is used once.
On a common name the sum of the second derivatives of $g$
is $2(f_x-f_y)^2$, and on other matches it is zero.

Subtract the sum of \eqref{ang:stat} multiplied by
$\alpha w_x f_x^2u_{xi}$ for a constant
$0<\alpha\le1/2$ to be fixed shortly. On a common name
symmetrize the edge term using
\[
  2(u_{xi}-u_{yi})(f_x^2u_{xi}-f_y^2u_{yi})
   =(f_x^2+f_y^2)g^i_{xy}
        +(f_x^2-f_y^2)(u_{xi}^2-u_{yi}^2).
\]
All contributions in this identity are taken as zero for
a pair of different names. The last term, summed with
weights $Q^i_{xy}/m$, costs at most
$C\sqrt{\tau}\|f\|_w^2$ by Cauchy--Schwarz,
\eqref{ang:rev}, \eqref{ang:low} and bounded angles.
Indeed, after factoring $|f_x^2-f_y^2|$, the two weighted
squared sums are bounded by $2E(f)$ and $4\|f\|_w^2$,
respectively, apart from the absolute angle bound.
The remaining edge term enters with a minus sign and is
$2\alpha m^{-1}\sum_{x,i,y}Q^i_{xy}f_x^2g^i_{xy}$
in absolute value.

In this last sum one may replace $g^i_{xy}$ by $e_{xi}$
at total cost at most
$C(\sqrt{\tau}+\log(D+1)/\kappa)\|f\|_w^2$.
In fact $g^i_{xy}=e_{xi}-b^i_{xy}+\kappa^{-1}\log K^i_{xy}$.
The logarithm has cost at most the entropy bound $\log(D+1)$
per row before division by $\kappa$. For the skew use
\[
 \left|\frac1m\sum_{x,i,y} Q^i_{xy} f_x^2 b^i_{xy}\right|
 \le\frac1{2m}\sum_{x,i,y}Q^i_{xy}|f_x-f_y|
                      (|f_x|+|f_y|)|b^i_{xy}|
 \le C\sqrt{E(f)}\|f\|_w .
\]
Here \eqref{ang:skew} is needed only where $f$ is nonzero,
using the reversed matched edge for the second endpoint.

It remains to bound, at each $x\in S$,
\[
 \Delta H_x-\alpha u_x\cdot\nabla H_x-2\alpha\overline e_x
        \le -H_x-2\alpha\overline e_x
                      +C_\varepsilon(m^{-1}+\alpha^2)
\]
by \eqref{ang:lap}. Since $H_x+\overline e_x\ge\delta/3$,
choose $\alpha=c_\varepsilon$ small enough that
$C_\varepsilon\alpha^2\le\alpha\delta/12$, and increase the
lower bound on $m$ so that $C_\varepsilon/m\le\alpha\delta/12$.
Making $\log(D+1)/\kappa$ and $\sqrt{\tau}$ sufficiently small
now absorbs the errors above, including $4E(f)$. Thus the
first two terms in \eqref{ang:second} summed over $d\le p$,
all directions and vertices with weights $w_x$, are at most
$-c_\varepsilon U$.

\subsection{Keeping the first derivatives zero}
For the same $f$ and direction $j$, use provisionally
\[
             \dot b^i_{xy}=c^i_{xy}(v_{xi}+v_{yi'}).
\]
This is skew under matched reversal and zero on the
crossing edges. Then $\dot g^i_{xy}+\dot b^i_{xy}
=2c^i_{xy}v_{xi}$, so \eqref{ang:stat} gives $\dot G_x=0$
where $v_x\ne0$, and \eqref{ang:first} gives the same at
all other vertices.

To make the square term small, replace the provisional value
on every match internal to $S$ by $z_x-z_y$, where
\begin{equation}\label{ang:solve}
 L_S z=B_j f,\qquad
 B_j f(x)=\frac1m\sum_{y\in S:\,j\in I_x\cap I_y}
                     K^j_{xy}c^j_{xy}(f_x+f_y).
\end{equation}
The right hand side is the internal row average of the
provisional correction. Its weighted sum on each component
of $S$ vanishes by \eqref{ang:rev} and antisymmetry.
Thus it is orthogonal to the kernel of $L_S$ and the equation
is solvable. On a singleton component both sides vanish and
we may take $z=0$ there. A sum over an empty positive spectrum
is zero. This replacement preserves $\dot G_x=0$.

The mixed term in the square in \eqref{ang:second} cancels
after summation, since
\[
      \sum_{x,i,y}Q^i_{xy}\dot g^i_{xy}\dot b^i_{xy}=0.
\]
Indeed the flow and $\dot g$ are symmetric under matched
reversal, while $\dot b$ is antisymmetric. Crossing terms
vanish. When summed over directions with weights $Q^i_{xy}/m$, all
terms $(\dot g^i_{xy})^2$ together are at most $CE(f)$.
The same bound holds for the provisional corrections on
edges outside the internal edges of $S$, since at least one
endpoint has $f=0$. For the replaced corrections the sum
for fixed $j$ is
\[
          2E_S(z)=2\sum_{\lambda_l>0}
                   \frac{|\langle h_l,B_j f\rangle_w|^2}{\lambda_l}.
\]
For arbitrary functions on $S$ we have
\begin{equation}\label{ang:ops}
 \sum_j\|B_j f\|_w^2\le C\|f\|_w^2/m,\qquad
 \sum_j\|B_j^* h\|_w^2\le C E_S(h)/m.
\end{equation}
For the first bound, each sum over $y$ in \eqref{ang:solve}
uses weights of total at most one. Apply Cauchy--Schwarz
there and use $|c^j_{xy}|\le2\pi$. Summing gives at most
\[
    \frac C{m^2}\sum_{x,y\in S,\ i\in I_x}Q^i_{xy}(f_x^2+f_y^2)
                      \le\frac C m\|f\|_w^2,
\]
where $x,y$ range over $S$ and $i$ ranges over $I_x$.
For the adjoint, swapping the endpoints in the term
containing $f_y$ and using \eqref{ang:rev} gives
\[
 B_j^*h(x)=\frac1m\sum_{y\in S:\,j\in I_x\cap I_y}
                     K^j_{xy}c^j_{xy}(h_x-h_y).
\]
Keeping this difference squared gives the second bound,
since $\sum_{x,y,i}Q^i_{xy}(h_x-h_y)^2=2mE_S(h)$ on $S$.

For $\lambda_l>\eta$ use Bessel's inequality in $l$ followed
by the first bound of \eqref{ang:ops}. This part of the sum
below is at most $\sum_{d,j}\|B_jf_d\|_w^2/\eta\le CU/(m\eta)$.
For each $0<\lambda_l\le\eta$ first sum in $d$. By
\eqref{ang:low} and the adjoint bound,
\[
 \sum_{j}\sum_{d\le p}|\langle h_l,B_jf_d\rangle_w|^2
 \le \sum_j\|B_j^*h_l\|_w^2\le C\lambda_l/m .
\]
There are at most $p$ such eigenvalues with multiplicity.
Combining the two estimates, we obtain
\[
 \sum_{d\le p}\sum_j\sum_{\lambda_l>0}
     \frac{|\langle h_l,B_j f_d\rangle_w|^2}{\lambda_l}
          \le C\left(\frac{U}{m\eta}+\frac p m\right).
\]
Since $U\ge p/64$ and $\eta=\tau/128$, the total contribution
of the final square term in \eqref{ang:second} is at most
\[
                    C\kappa\left(\tau+\frac1{m\tau}\right)U.
\]
Choose $a_\varepsilon$ small, then $A_\varepsilon$ large
to meet all previous conditions, and finally
$B_\varepsilon$ large. The last display has coefficient
at most $C(a_\varepsilon+1/(B_\varepsilon a_\varepsilon))$,
which can be made less than the negative margin
$c_\varepsilon$ in the preceding calculation. All choices
are within the stated polynomial bounds.

There is therefore at least one direction with
$\sum_x w_x\ddot G_x<0$. Since $\dot G_x=0$ everywhere,
this is exactly the second derivative of \eqref{ang:min}
in that direction with $\sigma$ fixed. The function
$v\mapsto(v_+)^3$ is twice continuously differentiable
also at zero. The contradiction proves \eqref{ang:drop}.

\subsection{The Borel iteration}
Take a list from Lemma~\ref{lem-tickets}(2) at radius $r$ with
failure fraction $\beta=1/(4L)$ and write $\ell$ for its length.
The boundary $D_0$ of a cell consists of the points whose
$r$-ball is not padded by this partition. Start with zero angles and zero
skews, for which $G_x\le2N+\log(D+1)/\kappa$.
Use $s=\delta/(16(L+1)\ell)$.
In a round go through the list in order, performing
\eqref{ang:drop} simultaneously in all cells of the current
partition. Crossing skews and angles at both ends of every
crossing edge are fixed, so the updates are compatible.
All operations are Borel by the finite minimizer construction.

If $G_x\le\delta/2$ just before some update, its value at
the end of that round is at most
$\delta/2+\ell s(L+1)<\delta$. Otherwise its total drop
in the round is at least
$3\ell s/4-\beta L\ell s=\ell s/2$, since $x$ is on the
boundary at most $\beta\ell$ times. In particular, an end value
at most $\delta$ stays at most $\delta$ at the ends of the
following rounds. From the uniform initial bound, finitely
many rounds suffice for $G_x\le\delta$ everywhere. Reading the
signs as above proves Theorem~\ref{thm-binary}. The cutoff,
eigenvectors and solutions of \eqref{ang:solve} were used only
to prove that a finite-cell minimum must give the desired
decrease. The Borel construction chooses just the minimizer.
\hfill$\square$

\subsection{The passage to finite alphabets}
A vacancy is a symbol outside the alphabet. The next bound
is independent both of the alphabet size and of the number
of possible names.

\begin{lemma}[Finite alphabets]\label{lem-alphabet}
Under the graph hypotheses of Theorem~\ref{thm-binary},
fix a positive integer $m$. Let $I_x$ have \emph{at most} $m$ names in a common finite pool,
and let $A_{xi}\subseteq\Omega$ for a fixed nonempty finite
set $\Omega$. Assume Borel data. If $0<\eps<1/2$ and
$m\ge C_1\eps^{-C_1}\log^2(2D)$, then a Borel choice of
acceptable values or vacancies with the same agreement rule
can attain at every $x$ at least
\begin{equation}\label{eq-alpha}
                 \sum_{i\in I_x}\frac{|A_{xi}|}{|\Omega|}
                         -\eps m
\end{equation}
occupied names. Here $C_1$ is absolute.
\end{lemma}

\begin{proof}
Add names from a disjoint set of $m$ dummy names, with empty
acceptable sets, until there are exactly $m$ names at every
vertex. Write $a=|\Omega|$. Take a common list of $2^h$
elements of $\Omega$, $h\ge1$, in which each multiplicity is
either $\floor{2^h/a}$ or $\ceil{2^h/a}$. For every subset
of $\Omega$ its frequency differs from its uniform probability
by at most $a/2^h$. Choose $h$ so that this is at most $\eps/2$.

Regard the list as the leaves of an ordered full binary tree,
the root at depth zero. Use one tree for each name. At a
vertex $x$, occupy a leaf with its listed value exactly when
acceptable there for the name. In the $m$ trees together the
fraction of occupied leaves is at least
\[
           \frac1m\sum_{i\in I_x}\frac{|A_{xi}|}{a}
                       -\frac{\eps}{2}.
\]
Jointly occupied copies of the same leaf of the same name agree
across any edge.

Proceed from depth $h-1$ down to zero. At depth $j$ use the
$m2^j$ pairs consisting of a name and a node at that depth
as the names in Theorem~\ref{thm-binary}. Allow a sign exactly
when its corresponding child is occupied, and use tolerance
$\eps_j=\eps/(4(j+1)^2)$. Copy the value of a selected child
to its parent and leave the parent vacant if no sign is selected.
If both ends of an edge occupy the same parent for a common
name, they selected the same child. Their values agree by the
induction hypothesis. At each $x$, the sum of the numbers of
allowed signs equals the previous number of occupied children.
Dividing the binary estimate by $m2^j$ shows that the occupied
fraction decreases by at most $\eps_j$.

The binary estimate applies at every depth with a single size
condition on $m$. Indeed
\[
 C\eps_j^{-C}2^{-j}
       \le C4^C\eps^{-C}\sup_{\ell\ge0}
                        (1+\ell)^{2C}2^{-\ell},
\]
and the supremum is finite. Increase $C_1$ accordingly.
Since $\sum_{j\ge0}(j+1)^{-2}\le2$, the total loss is at
most $\eps/2$ in addition to the list approximation. At the
roots this gives \eqref{eq-alpha}. Dummy names remain vacant.
Every step is Borel and the number of steps is finite.
\end{proof}

\section{Three partitions at each position}\label{sec:three}

We now use the alphabet estimate at successively smaller
distance scales. The important feature of the resulting bound
is that it does not depend on the length of the list.

\begin{proposition}\label{thm-three}
There is an absolute constant $C_2$ such that for any positive
integers $b,Q$ there are Borel partitions $P_{s,a}$ of finite
mesh, $s\in[Q]$, $a\in[3]$, with
\begin{equation}\label{eq-three}
   \#\{s\in[Q]: B(x,b)\not\subseteq [x]_{P_{s,a}}
               \text{ for every }a\in[3]\}\le C_2 b^2
                       \qquad(x\in X).
\end{equation}
The partitions and their mesh bounds may depend on $Q$.
\end{proposition}

At scale $R$ a partial labeling is a Borel label on a Borel
domain, with fibers of uniformly bounded diameter, for which
any two labeled points at distance at most $R$ have equal
labels. We use labels in standard Borel spaces. There are
three such labelings, called columns, at each position.
A position is \emph{vacant at $x$} if none of its three
columns labels $x$. No consistency between different columns
is required.

\begin{lemma}\label{lem-extend}
Fix integers $r\ge1$, $k\ge32$ and $R=kr$. Suppose a finite
list at scale $R$ has at most $h$ vacant positions at each
vertex, where $h$ is a nonnegative integer. For $0<\eps<1/2$
one can extend the labelings to scale $r$, preserving old
labels, so that each vertex has at most
\begin{equation}\label{eq-extension}
          \big((10/k)^3+\eps\big)h+
                     C_3\eps^{-C_3}\log^2(2V(r))
\end{equation}
vacant positions, with $C_3$ absolute. Each old fiber fills
its closed $R/8$-neighborhood and grows only within its closed
$R/2$-neighborhood. Each newly created fiber is contained in
a cell of a fixed menu from Lemma~\ref{lem-tickets} at radius
$r$ with error $1/k$.
\end{lemma}

\begin{proof}
Choose the list in Lemma~\ref{lem-tickets}(2), called the menu,
once at this scale. In each column of each
position let $U$ denote the old domain, and put
$u(x)=\inf_{z\in U}\rho(x,z)$ with the value $\infty$ if the component
does not meet $U$. All distances below refer to the domain
\emph{before} the extension. The function $u$ is Borel by
testing successive balls. When $u(x)\le R/3$ all closest
points have the same label since they are at mutual distance
at most $2R/3$. Use the first of them to read this label.

First label every $x$ with $u(x)\le R/8$ in the column by
the closest old label. This is compulsory and preserves all
previous labels. It extends each old fiber to its entire
closed $R/8$-neighborhood, since a closest old point and any
old point within $R/8$ of $x$ must have equal labels.

For each $x$ take as its set of names precisely the positions
still vacant there after the compulsory assignments. Its
size $b_x$ is at most $h$. We apply Lemma~\ref{lem-alphabet}
on $G_r$, whose degree is at most $d_*=\max(2,V(r))$.

The alphabet for one name consists of triples of pairs
$(t,P)$, one pair for each column. In a pair $t$ is an
integer in $[\ceil{R/8},\floor{R/3}]$ and $P$ is an indexed
entry of the menu. Under the uniform law the six coordinates
are independent. In the relevant column the pair succeeds
at $x$ under either of the following rules.
\begin{enumerate}
\item If $u(x)\le t$, copy the closest old label.
\item If $u(x)>t+r$ and $P$ pads $B(x,r)$, use its cell at
$x$ as a fresh label, tagged by the creation step and the
menu index.
\end{enumerate}
The second rule includes $u(x)=\infty$ when padding holds.
A triple is acceptable when at least one pair succeeds.
All acceptable sets are Borel, using the finite-set codes
for cells. Tags distinguish every fresh label from old ones
in that column.

There are at least $5R/24-1\ge R/8$ thresholds. For fixed
finite $u(x)$ at most $r$ of them satisfy $t<u(x)\le t+r$.
The menu misses with probability at most $1/k$. Each pair
therefore fails with probability at most $8/k+1/k$, including
the case of infinite distance. For a given name the fraction
of rejected triples is at most $(10/k)^3$ by independence.

Use
\[
      m=\max\{h,\ceil{C_1\eps^{-C_1}\log^2(2d_*)}\}
\]
in Lemma~\ref{lem-alphabet}. For each selected triple make
all its successful assignments and leave the other columns
as they were. At $x$ the number of vacancies left is at most
\[
           (10/k)^3 b_x+\eps m
   \le \big((10/k)^3+\eps\big)h+
                     C_3\eps^{-C_3}\log^2(2V(r)).
\]
This uses $V(r)\ge1$ and absorbs the rounding into $C_3$.
It is important here that the error involves a bound on the
number of remaining vacant positions, even if their union
over all vertices is very large.

Check consistency in one column at one position for two
labeled points $x,y$ with $\rho(x,y)\le r$. If both assignments
use chosen triples, the triples agree by the common-name
condition. They cannot use different successful rules, since
$u$ varies by at most $r$ on this pair when finite, and is
infinite simultaneously otherwise. If both copy, their old
points are at distance at most $2R/3+r\le R$ and have the
same label. If both use fresh labels, their common menu
entry puts them in the same cell by padding. If one point is
compulsory, the other is at distance at most $R/8+r$ from
$U$, precluding a fresh label for every possible threshold.
The two old points used are again at distance at most
$2R/3+r$. These cases cover every pair of labeled points.
All old labels were assigned within $R/3$ of their old fibers,
and a fresh fiber lies in a single menu cell. This proves
the remaining bounds and finiteness of all fibers.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm-three}]
Put $k=8000$, $\eps=1/(8k^2)$ and
$\theta=(10/k)^3+\eps$. Then $\theta k^2=1/4$.
Let $s_j=b k^j$ for $j\ge0$. Take any integer $J\ge1$
such that $Q\le s_J^2$. At scale $s_J$ start with $Q$ positions,
all three columns empty at every position. Apply
Lemma~\ref{lem-extend} to the entire list, from $s_J$ down
to $s_{J-1}$, and so on down to $s_0$.

Let $h_j$ be the largest number of vacant positions at any
point after reaching scale $s_j$. We have $h_J=Q$, and by
\eqref{eq-extension} and \eqref{eq-growth},
\[
       h_j\le\theta h_{j+1}+C s_j^2 \qquad(0\le j<J).
\]
Here the fixed choices of $k,\eps$ cost only absolute constants.
Set $a_j=h_j/s_j^2$. We have $a_J\le1$ and
$a_j\le a_{j+1}/4+C$, so $a_1\le\max\{1,4C/3\}$.
In particular $h_1\le C' s_1^2=C'k^2 b^2$, including when
$J=1$.

If a position was occupied at $x$ at scale $s_1$, the compulsory
extension in the last step labels all of $B(x,b)$ identically
in one column, since $s_1/8\ge b$. Give all remaining
unlabeled points in each column distinct fresh singleton labels.
Equality of labels defines the desired partitions. The missed
positions at $x$ are among its at most $h_1$ vacancies at
scale $s_1$. The mesh is finite because each new fiber starts
inside a cell of finite mesh and grows by at most a bounded
distance at each of finitely many steps.
\end{proof}

\section{A Borel local lemma on finite charts}\label{sec:local}

We next prove a Borel version of the local lemma suited to
the orbit metric. We will assign one finite-valued variable to
each point. A \emph{chart} is a finite set of variables with
a positive weight. The charts will allow us to control every
test involving the next variable while exposing variables in
a Borel order. For background on the
alternating independent-set polynomial in the local lemma see
Scott and Sokal \cite{SS}. We include the polynomial facts.

\begin{lemma}[Finite charts]\label{lem-charts}
Suppose there is
one variable at each vertex with values in a common nonempty
finite alphabet $\Omega$. For a fixed positive integer $L$ each vertex
$x$ indexes a forbidden test on the variables in
$U_x=B(x,L)$. The set of forbidden assignments is Borel in
$x$ and the assignment on the sorted finite set $U_x$.
Suppose each test has probability at most $p$ under independent
uniform values, where $0<p<1$. Suppose also that for each $x$
at most $m_0$ sets $U_y$ meet $U_x$, counting indices and
including $x$, with $m_0$ a positive integer. If
\begin{equation}\label{eq-slack}
                        4m_0\sqrt p<1 ,
\end{equation}
there is a Borel labeling of the variables avoiding every test.
\end{lemma}

\begin{proof}
\emph{Charts and their weights.}
Use probability rows $\mu_v$ from \eqref{eq-rows} for radius
$L$ and variation at most $1/V(L)$, with a common support
radius $S'$. For each $y$ there are only finitely many
$v$ with $\mu_v(y)>0$, all in $B(y,S')$. List the distinct
positive values as $t_1<\cdots<t_b$ and put $t_0=0$.
For $1\le i\le b$ make a chart indexed by $j=(y,i)$ with
\[
           C_j=\{v:\mu_v(y)\ge t_i\},\qquad
           \lambda_j=t_i-t_{i-1}>0.
\]
The chart indices retain multiplicities even if two sets
coincide. Each variable belongs to finitely many charts with
\begin{equation}\label{eq-chartvar}
                       \sum_{j:v\in C_j}\lambda_j=1
\end{equation}
by summation over levels. Say $j$ sees test $x$ if
$C_j\cap U_x\ne\varnothing$, and let $\mathcal J_x$ be the
set of such indices. This is finite and nonempty. Each
chart sees only finitely many tests, since those containing
a fixed variable $v$ are indexed by $B(v,L)$. The weights
satisfy
\begin{equation}\label{eq-charttest}
 \sum_{j\in\mathcal J_x}\lambda_j
  =\sum_y\max_{v\in U_x}\mu_v(y)
  \le 1+\sum_{v\in U_x}\|\mu_v-\mu_x\|_1\le2 .
\end{equation}
The equality follows by summing the levels met by at least
one variable in $U_x$. All these finite incidence lists and
weights are Borel by Section~\ref{sec:borel}.

\smallskip\noindent
\emph{The finite polynomial.}
In chart $j$ use the finite graph of all tests it sees,
joining different tests when their \emph{full} domains
intersect, even if the intersection is outside $C_j$.
Its degree is at most $m_0-1$. On any such finite graph with
nonnegative scores $z_i$ at its vertices define
\[
 P(W)=\sum_{\substack{I\subseteq W\\ I\ {\rm independent}}}
                       (-1)^{|I|}\prod_{i\in I}z_i.
\]
In particular $P(\varnothing)=1$. Call the scores admissible
when $P(W)>0$ for every vertex subset $W$. Each admissible
score is strictly less than one, by taking a singleton.

Initially give every test in every chart score $\sqrt p$.
These scores are admissible. In fact for $i\in W$ we have,
writing $N(i)$ for the open neighborhood and $B=W\setminus\{i\}$,
\begin{equation}\label{eq-delete}
          P(W)=P(B)-z_iP(B\setminus N(i)).
\end{equation}
Induct on $|W|$ to prove positivity and
$P(W)/P(B)\ge 1-1/(2m_0)$. The ratio
$P(B\setminus N(i))/P(B)$ is a product of at most $m_0$
inverse ratios on smaller sets, hence at most
$(1-1/(2m_0))^{-m_0}\le2$ by Bernoulli's inequality.
Equation~\eqref{eq-delete} and \eqref{eq-slack} prove the
induction, starting from the empty set.

We need the following fact for \emph{arbitrary} admissible
scores. For fixed $T$ the quotient $P(W\setminus T)/P(W)$
is nondecreasing under enlargement of $W$. For deletion of a
single $i$ it is one if $i\notin W$, and otherwise equals
\[
         \left(1-z_i\frac{P(B\setminus N(i))}{P(B)}\right)^{-1}
                       \ge1.
\]
Induct on the size of the larger set being compared. When
both contain $i$, apply the general assertion at smaller
size to deletion of $N(i)$ after removing $i$. Positivity
of the denominators gives the desired comparison. This
proves the single-deletion assertion at the current size.
For general $T$, delete its vertices in the same fixed order
in the two sets and multiply the single-deletion inequalities.
This completes the induction.

In particular suppose $K$ is a clique and $B$ now denotes
its complement in the chart graph. With scores on $B$ fixed,
the precise condition for replacement scores $z'_i\ge0$ on
$K$ to preserve admissibility is
\begin{equation}\label{eq-clique}
      \sum_{i\in K}c_i z'_i<1,\qquad
             c_i=\frac{P(B\setminus N(i))}{P(B)}>0 .
\end{equation}
An independent set uses at most one vertex of $K$, giving
the condition for positivity on the full graph after division
by $P(B)$. On any subset, terms for absent clique vertices
drop out and the coefficients for the others can only
decrease by the quotient comparison on $B$. This proves
sufficiency as well.

\smallskip\noindent
\emph{Exposing one variable.}
For test $x$ let $a_x$ be its probability with the currently
fixed values in $U_x$ and independent uniform values on the
unfixed part. Keep admissible scores $z_{xj}$ in each chart
where the test occurs, with the invariant
\begin{equation}\label{eq-prod}
                 a_x\le\prod_{j\in\mathcal J_x}
                                  z_{xj}^{\lambda_j}.
\end{equation}
This holds at the outset by \eqref{eq-charttest} and the
initial value $\sqrt p$. Treat $0^\lambda$ as zero for
$\lambda>0$.

At a still unfixed variable $v$ consider the tests
$K=\{x:v\in U_x\}$. In every chart containing $v$ all these
tests occur and form a clique. For $b\in\Omega$ let $a_x(b)$
be the probability if $v$ is set to $b$. For $x\in K$ put
\[
 r_x(b)=
 \begin{cases}
   a_x(b)/a_x &\text{if }a_x>0,\\
   1 &\text{if }a_x=0 .
 \end{cases}
\]
In the second case every $a_x(b)$ is zero, since their
uniform average is zero. Each $r_x$ has mean one.
For $j$ containing $v$ take the coefficients $c_{xj}$ of
\eqref{eq-clique} for this clique and set
\[
 d_j(b)=1-\sum_{x\in K} c_{xj}z_{xj}
                +\sum_{x\in K} c_{xj}z_{xj} r_x(b).
\]
It is strictly positive by the old clique inequality, and of
mean one. By \eqref{eq-chartvar} some $b$ satisfies
\[
               \sum_{j:v\in C_j}\lambda_j d_j(b)\le1 .
\]
Choose the first such $b$ in a fixed order, set the variable
to it and replace the scores only for $x\in K$, $v\in C_j$ by
\[
                    z'_{xj}=z_{xj}\,\frac{r_x(b)}{d_j(b)} .
\]
The new clique sum is strictly below one because the divisor
exceeds the second sum defining $d_j(b)$ by a positive
quantity. Thus all charts remain admissible. If $a_x>0$ and
$r_x(b)>0$ for an incident test, its product in
\eqref{eq-prod} changes by the factor
\[
        \frac{r_x(b)}{\prod_{j:v\in C_j}d_j(b)^{\lambda_j}}
                          \ \ge\ r_x(b)
\]
by the weighted arithmetic-geometric mean inequality. Here
every chart containing $v$ sees $x$, and their weights add
to one. The cases of a zero new probability are immediate.
All other test probabilities and products are unchanged.

\smallskip\noindent
\emph{Borel scheduling.}
Join distinct variables if they belong to a common chart or
a common test. This is a locally finite Borel graph by the
incidence bounds. Process a countable proper Borel coloring
from Section~\ref{sec:borel} in order. At one color each chart
and each test is modified by at most one exposure. All
coefficients and probabilities used by that exposure are
computed from the state before the color, by finite sums,
products, comparisons and enumeration of finite assignments.
A chart computation uses its own scores and the probabilities
for tests incident to the variable being exposed. Those
probabilities cannot be altered by a different exposure of
the same color. Thus the simultaneous updates preserve the
two invariants and are Borel.

Every variable eventually receives a value. Every test
involves finitely many variables, so after a finite number
of colors its probability is zero or one. Its product in
\eqref{eq-prod} is strictly below one by admissibility and
positive chart weights. Therefore its probability is zero.
This proves the assertion at every vertex.
\end{proof}

The support radius $S'$ used to make the charts enters no
part of \eqref{eq-slack}. The graph controlling that inequality
uses intersections of the original test domains. Larger charts
can increase the number of variables that must be separated
in the Borel coloring, where local finiteness suffices.

\section{The fourth column and paths of misses}\label{sec-four}

Call each position of a list a \emph{slot}. We bound joint
misses in increasing slots even when the site moves between
slots. The bound on the number of misses is fixed before we
choose the length of the list.

\begin{lemma}[Four partitions per slot]\label{lem-four}
Given positive integers $R,A$, there is a positive integer
$K_0$ such that for \emph{every} $K\ge K_0$ and \emph{every}
positive integer $Q$ there are four Borel partitions
$P_{s,a}$ at each slot $s\in[Q]$, $a\in[4]$, with a common
finite mesh bound. Put
\[
 I_s(x)=\ind\{B(x,2R)\not\subseteq[x]_{P_{s,a}}
                                   \text{ for all }a\in[4]\}.
\]
There are no slots and sites satisfying
\begin{equation}\label{eq-path}
 \begin{gathered}
   1\le s_1<\cdots<s_K\le Q,\qquad
   I_{s_i}(x_i)=1\quad(1\le i\le K),\\
   \sum_{i=1}^{K-1}\rho(x_i,x_{i+1})\le KA .
 \end{gathered}
\end{equation}
Sites may repeat. The common mesh bound may depend on $Q$.
\end{lemma}

Rounding $R$ and $A$ up gives the same assertion for positive
real radii and travel allowances. We will use only integers.

\begin{proof}
\emph{The choices preceding $Q$.}
By Proposition~\ref{thm-three} choose
$H=\max\{1,\ceil{C_2(2R)^2}\}$.
For any $Q$ three deterministic columns can
be chosen with
\begin{equation}\label{eq-H}
 \#\{s\in[Q]:B(x,2R)\not\subseteq[x]_{P_{s,a}}
                    \text{ for all }a\in[3]\}\le H
                         \qquad(x\in X).
\end{equation}

Use the first part of Lemma~\ref{lem-tickets} at radius $2R$
with error
\begin{equation}\label{eq-eta}
                        \eta=H^{-1}M^{-14A}.
\end{equation}
Fix the resulting rule with parameters $S,m,N$, increasing
$S$ to an integer if necessary. Choose $K_0\ge1$ with
$K_0 A\ge 2R+S$. This finishes the choices that have to be
made without knowing the length of the row.

\smallskip\noindent
\emph{Tests for the last column.}
Take any integer $K\ge K_0$ and any $Q\ge1$. Fix the first
three columns for this $Q$ as in \eqref{eq-H}. For the
fourth use an independent copy of the random rule at each
slot. More precisely the single variable at a vertex lies
in the finite product
\[
                           [N]^{[Q]\times[m]},
\]
with uniform law, and the coordinates of slot $s$ supply
the priorities there. For each $x$ forbid the existence of
a witness to \eqref{eq-path} with $x_1=x$. All its sites
must lie in $B(x,KA)$. Testing the fourth column at those
sites uses only variables in
\begin{equation}\label{eq-L}
        U_x=B(x,L),\qquad L=KA+2R+S\le2KA .
\end{equation}
Take the full ball as the domain of this test. All lists of
candidate sites, slots and restricted assignments are finite
and can be enumerated Borelly. The padding predicates for
the first three columns are fixed Borel data. Computing them
introduces no further random variables, regardless of the
diameters of the cells.

\smallskip\noindent
\emph{Counting the witnesses.}
For fixed $x_1=x$ the number of possible site sequences is
at most
\begin{equation}\label{eq-count}
           \binom{KA+K-1}{K-1} M^{KA}
       \le 2^{(A+1)K}M^{KA}\le M^{3AK}.
\end{equation}
Indeed, specify the $K-1$ successive integer distances with
sum at most $KA$. Adding a slack variable gives the binomial
count. For distances $d_i$ the choices of the next sites
number at most $\prod_i M^{d_i}$ by \eqref{eq-growth}.
This includes distance zero and the empty list of distances
for $K=1$. The last inequality uses $A+1\le2A$ and $M\ge3$.

For a fixed sequence of sites, \eqref{eq-H} leaves at most
$H$ choices for $s_i$ at each $x_i$. Thus there are at most
$H^K$ relevant increasing slot sequences, independently of
$Q$. For each of these specified sequences the fourth-column
misses have joint probability at most $\eta^K$. They use
distinct slot coordinates even when the sites coincide or
the balls overlap. By the union bound the probability of the
forbidden test at $x$ is at most
\begin{equation}\label{eq-p}
                 M^{3AK}H^K\eta^K=M^{-11AK}=:p .
\end{equation}
The bound on possible slot sequences is the reason the error
in \eqref{eq-eta} could be prescribed before $Q$.

An intersection $U_x\cap U_y\ne\varnothing$ implies
$\rho(x,y)\le2L$. By \eqref{eq-growth} and \eqref{eq-L}
the number of such $y$, including $x$, is at most
$M^{2L}\le M^{4KA}=:m_0$. Now
\[
                4m_0\sqrt p=4M^{-3KA/2}
                           \le 4\cdot 4^{-3/2}=1/2<1 .
\]
Lemma~\ref{lem-charts} gives a Borel assignment avoiding all
the forbidden tests. The fourth partitions are Borel and
have mesh at most $2S$. The maximum of this number and
the finitely many first-three-column bounds is finite.
\end{proof}

\section{Successive rows and their synchronization}\label{sec-sync}

\subsection{Order of the choices}
We use one row of Lemma~\ref{lem-four} at each stage $n\ge1$,
with parameters $R_n,A_n,K_n,Q_n$ and mesh bound $D_n$.
By a row we mean the list of quadruples at that stage.
We will arrange
\begin{equation}\label{eq-spacing}
                    Q_n=K_{n+1}+1,\qquad R_{n+2}>D_n .
\end{equation}
The first relation will allow a recursion from one row to
the preceding row. The second provides room for merging
partitions two stages apart.

Start with $R_1=1$ and $R_2=2$. At stage $n$, once $R_n$
is available, put
\[
                        A_n=2^{n+6}R_n
\]
and choose $K_n$ at least the threshold in
Lemma~\ref{lem-four} for $R_n,A_n$, and at least $K_{n-1}$
when $n>1$. At stage one nothing else is needed. At each
stage $n\ge2$ perform the following operations in order.
\begin{enumerate}
\item Set $Q_{n-1}=K_n+1$. Construct the entire row $n-1$
using its already chosen $R_{n-1},A_{n-1},K_{n-1}$ at this
length. Choose an integer bound $D_{n-1}$ on its meshes,
enlarging it if needed to make the bounds nondecreasing.
\item Choose an integer
\[
                R_{n+1}>\max\{R_n,D_{n-1},n+1\}.
\]
\end{enumerate}
This gives \eqref{eq-spacing} and strictly increasing radii
tending to infinity. In particular the possibly very large
mesh of row $n-1$ is learned only after $K_n$ is chosen.
There is no restriction on the ratio $K_n/K_{n-1}$.
Denote the resulting partitions by $P_{n,s,a}$ and the joint
miss indicators by $I_{n,s}$.

\subsection{A function of the position in one row}
Suppress $n$ for a single row.

\begin{lemma}\label{lem-cumul}
There is a Borel function $F:X\times[0,Q]\to[0,K]$,
linear in the second variable on each $[s-1,s]$, with
$F(x,0)=0$ and
\begin{align}
    0&\le F(x,v)-F(x,u)\le v-u
                            &&(0\le u\le v\le Q),\label{eq-time}\\
    |F(x,u)-F(y,u)|&\le \rho(x,y)/A
                            &&(x\,E_\rho\,y),\label{eq-space}\\
    I_s(x)&\le F(x,s)-F(x,s-1)
                            &&(s\in[Q]).\label{eq-reward}
\end{align}
In particular a slope strictly below one in slot $s$ at $x$
certifies that some column there pads $B(x,2R)$.
\end{lemma}

\begin{proof}
Start with $G_0(x)=0$ and successively put
\begin{equation}\label{eq-envelope}
 G_s(x)=\sup_{y\,E_\rho\,x}
              \left(G_{s-1}(y)+I_s(y)-\rho(x,y)/A\right).
\end{equation}
Inductively $0\le G_s\le s$, using $y=x$ for the lower
bound. Terms from outside $B(x,sA)$ are negative, so the
supremum is a finite maximum over that ball and is Borel.
Using the full common component in \eqref{eq-envelope} shows
that $G_s$ is $1/A$-Lipschitz there, since each function of
$x$ in the supremum is. The choice $y=x$ gives the lower
bound in
\begin{equation}\label{eq-incr}
              I_s(x)\le G_s(x)-G_{s-1}(x)\le1.
\end{equation}
For the upper bound use $G_{s-1}(y)-\rho(x,y)/A\le G_{s-1}(x)$,
valid also for $s=1$.

Expanding the successive maxima gives a maximizing sequence
$y_1,\ldots,y_s$, with $y_{s+1}=x$, for which
\[
            G_s(x)=\sum_{i=1}^s I_i(y_i)
                         -\frac1A\sum_{i=1}^s\rho(y_i,y_{i+1}).
\]
If this exceeds $K$, the number $k$ of rewards equal to
one exceeds $K$ and total travel is less than $A(k-K)$.
Drop all zero rewards and the terminal point. Keeping
the remaining points in order with their original slots
does not increase travel by the triangle inequality.
Group the first $K\floor{k/K}$ rewarded sites into consecutive
groups of size $K$. Each full group has internal travel
strictly greater than $KA$ by \eqref{eq-path}. Their internal
travels sum to at most the travel of the shortened path and
yet exceed
\[
                         KA\floor{k/K}\ge A(k-K).
\]
This contradiction gives $G_s\le K$. Linear interpolation
of the $G_s$ now proves the lemma by \eqref{eq-incr} and
the spatial bounds at the two endpoints of each slot.
\end{proof}

\subsection{The least solution}
Restore the index $n$ and call the functions of
Lemma~\ref{lem-cumul} $F_n$.

\begin{lemma}\label{lem-least}
There are Borel functions $p_n:X\to[1,Q_n]$ satisfying
\begin{equation}\label{eq-recur}
             p_n(x)=1+F_{n+1}(x,p_{n+1}(x))
                          \qquad(n\ge1).
\end{equation}
They can be chosen so that at each $x$ there are infinitely
many $n$ with
\begin{equation}\label{eq-strict}
            F_n(x,p_n(x))-F_n(x,p_n(x)-\tfrac12)<\tfrac12 .
\end{equation}
Moreover
\begin{equation}\label{eq-close}
      |p_n(x)-p_n(y)|\le \rho(x,y)\sum_{j>n} A_j^{-1}
                       \qquad (x\,E_\rho\, y).
\end{equation}
\end{lemma}

\begin{proof}
The map $u\mapsto1+F_{n+1}(x,u)$ is continuous,
nondecreasing, $1$-Lipschitz and takes $[1,Q_{n+1}]$ into
$[1,Q_n]$ by \eqref{eq-spacing}. At terminal stage $N$ take
$p_N^{(N)}(x)=1$ and use \eqref{eq-recur} backwards for
$n<N$. For fixed $n$ these values increase weakly as
$N\ge n$ increases. Indeed at the old terminal stage the new
value is at least one, and all the maps are nondecreasing.
Their limits $p_n$ are Borel, in the indicated intervals,
and solve \eqref{eq-recur} by continuity.

At each point the solution is coordinatewise least even when
restricted to any tail. Given any other solution on a tail,
its value at each $N$ on that tail is at least one. Backward
comparison with $p^{(N)}$ and passage to the limit prove
the assertion at every index on the tail.

Fix $x$. If \eqref{eq-strict} holds only finitely often, the
increment in it must equal $1/2$ for every $n\ge n_0$ by
\eqref{eq-time}. Then $F_n(x,p_n(x))\ge1/2$ there, since $F_n$
is nonnegative. Applying this bound at $n+1$ in
\eqref{eq-recur} gives $p_n(x)\ge3/2$ for $n\ge n_0$.
Writing
$q_n=p_n(x)-1/2$ for $n\ge n_0$ gives $1\le q_n\le Q_n$ and
\[
       1+F_{n+1}(x,q_{n+1})
          =1+F_{n+1}(x,p_{n+1}(x))-\tfrac12=q_n .
\]
This is a strictly smaller solution on the tail, a
contradiction.

For the spatial bound compare the finite recursions first.
At stage $N$ their values at $x,y$ coincide. By
\eqref{eq-time} and \eqref{eq-space}, for $j<N$,
\[
 |p_j^{(N)}(x)-p_j^{(N)}(y)|
 \le |p_{j+1}^{(N)}(x)-p_{j+1}^{(N)}(y)|
                        +\rho(x,y)/A_{j+1}.
\]
Sum from $j=n$ to $N-1$ and take the limit to obtain
\eqref{eq-close}.
\end{proof}

\subsection{A fixed finite set of candidate partitions}
For $y\in B(x,2R_n)$ we have
\begin{equation}\label{eq-quarter}
 |p_n(x)-p_n(y)|\le 2R_n\sum_{j>n}\frac{2^{-j-6}}{R_j}
                  \le 2^{-n-5}<\tfrac14 .
\end{equation}
We use this estimate to select slots on a ball. There are
two choices for the parity of the slot and four choices for
the column. These eight possibilities suffice at every stage.

\begin{lemma}\label{lem-candidates}
There is a sequence of families of eight Borel partitions
$(T_n^c)_{c\in\mathcal C}$, $\mathcal C=\{0,1\}\times[4]$,
with mesh at most $D_n$ at stage $n$, such that for each $x$
there are infinitely many $n$ at which some $T_n^c$ pads
$B(x,2R_n)$.
\end{lemma}

\begin{proof}
At a stage with \eqref{eq-strict} put $p=p_n(x)$.
The increment of $F_n(x,\cdot)$ over $(p-1/2,p]$ is
strictly less than the length of the interval. Hence some
slot $(s-1,s]$ meeting this interval in positive length has
slope strictly below one. In particular
\[
                  -\tfrac12<s-p<1.
\]
By \eqref{eq-reward}, $I_{n,s}(x)=0$, so some column
$a\in[4]$ pads $B(x,2R_n)$ at that slot.

For each parity $e\in\{0,1\}$ and point $y$, take the unique
integer of parity $e$ in
\[
           [\,p_n(y)-\tfrac34,\ p_n(y)+\tfrac54\,).
\]
This interval has length two. Replace the integer by the
nearest endpoint if it lies outside $[1,Q_n]$. Denote the
result by $s_n^e(y)$. For $c=(e,a)$ define
$T_n^c$ by equality of the labels
\begin{equation}\label{eq-candidate}
          \big(s_n^e(y),[y]_{P_{n,s_n^e(y),a}}\big).
\end{equation}
These are Borel labels, using the sorted code for the cell.
Including the slot ensures that every new cell is contained
in a cell of one fixed partition and thus has diameter at
most $D_n$.

Take $e$ to be the parity of the successful slot $s$ above.
For all $y\in B(x,2R_n)$, the two strict bounds on $s-p$ and
\eqref{eq-quarter} give
\[
            -\tfrac34<s-p_n(y)<\tfrac54 .
\]
Thus the integer chosen throughout the ball is $s$, already
in $[1,Q_n]$. With the padding column $a$, the label
\eqref{eq-candidate} is constant on this ball.
Lemma~\ref{lem-least} supplies infinitely many such stages.
\end{proof}

\section{Permanent mergers on the two parities}\label{sec-parity}

We have used consecutive stages to choose the slots. We now
use stages two apart to preserve old classes. Recall that
$E_\rho=E_\Gamma^X$ is the finite-distance relation.

\begin{proof}[Proof of Theorem~\ref{thm-weiss}]
For $c\in\mathcal C$ and $b\in\{0,1\}$ construct an
increasing sequence $E_n^{c,b}$ starting with equality at
$n=0$. A stage $n\ge1$ is active for this sequence if
$n\equiv b\pmod 2$. At other stages leave it unchanged.
At an active stage write $E=E_{n-1}^{c,b}$ and $T=T_n^c$.
Let
\[
              Y=\{y:[y]_E\subseteq[y]_T\},\qquad
              E_n^{c,b}=E\ \cup\ \big(T\cap(Y\times Y)\big).
\]
The set $Y$ is Borel by enumeration of $E$-classes. It is
$E$-invariant, and $E$ restricted to $Y$ is contained in
$T$. Thus the new classes on $Y$ are the nonempty intersections
of $T$-classes with $Y$, and every old class outside $Y$
is unchanged. Equivalently, in each cell of $T$ all old
classes lying wholly in that cell are merged. This is an
increasing Borel update with finite classes. It stays inside
$E_\rho$. The bound on the mesh after stage $n\ge1$ is $D_n$
for each sequence, by monotonicity of the bounds.

Suppose $n$ is active and $T_n^c$ pads $B(x,2R_n)$. At
the first active stage all old classes are singletons.
Otherwise the last update of this particular sequence was
at $n-2$. Its old classes have mesh at most $D_{n-2}<R_n$
by \eqref{eq-spacing}. Consequently any old class meeting
$B(x,R_n)$ is contained in $B(x,2R_n)$, hence wholly
contained in the padding cell. The update gives
\begin{equation}\label{eq-capture}
                      B(x,R_n)\subseteq[x]_{E_n^{c,b}} .
\end{equation}
This is the step where the one intervening stage is used.
The bound on $D_{n-1}$ plays no role in \eqref{eq-capture}.

By Lemma~\ref{lem-candidates} and the finite pigeonhole
principle, for each $x$ one of these $16$ sequences
satisfies \eqref{eq-capture} at infinitely many stages.
Since $R_n$ tends to infinity, for this pair $(c,b)$ we have
\[
              [x]_{E_\infty^{c,b}}=[x]_{E_\rho},\qquad
              E_\infty^{c,b}=\bigcup_{n\ge0}E_n^{c,b}.
\]
Each union is a Borel equivalence relation contained in
$E_\rho$. For fixed $(c,b)$ the set $Z_{c,b}$ of $x$ with
the displayed equality is Borel. Its complement is the
union, over $g\in\Gamma$, of the Borel sets on which
$(x,gx)\notin E_\infty^{c,b}$. Equality of classes shows that
$Z_{c,b}$ is $E_\rho$-invariant.

Order the $16$ pairs once and for all. Assign to each point
the first pair whose $Z_{c,b}$ contains it. The assignment
is Borel and constant on each orbit. At stage $n$ use
the chosen $E_n^{c,b}$ on each of the resulting invariant
pieces. The union of these restrictions is a finite Borel
equivalence relation of mesh at most $D_n$ for $n\ge1$.
These relations increase to $E_\rho$, as required.
\end{proof}

\noindent\begin{minipage}{\textwidth}
\small
\textsc{School of Mathematical Sciences and School of Pre-university,}\\
\textsc{Dalian Minzu University}\\[0.4em]
\textit{Email address:}\enspace
\href{mailto:wangruijun@dlnu.edu.cn}{\texttt{wangruijun@dlnu.edu.cn}}
\end{minipage}
\end{document}